\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{patterns}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,
  pdftitle={Symplectic and Orthogonal Galois Images Break the Single-Prime Barrier up to Rank Six},
  pdfauthor={Dave Goel}]{hyperref}

\definecolor{identGreen}{RGB}{18,108,56}
\definecolor{identFill}{RGB}{156,208,176}
\definecolor{openGray}{RGB}{78,84,94}
\definecolor{openFill}{RGB}{245,247,250}

\title[Symplectic and Orthogonal Galois Images up to Rank Six]{Symplectic and Orthogonal Galois Images Break the Single-Prime Barrier up to Rank Six}

\author{Dave Goel}
\date{}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-0.85em}
{\small \href{https://doi.org/10.5281/zenodo.25327902}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/QSTDP.MFOXS}{mathpreprints.org/QSTDP.MFOXS}}
\vspace{0.55em}
\end{center}

\begin{abstract}
We determine simultaneous integral Galois images in ranks four, five and six with symplectic or orthogonal monodromy. For a regular algebraic cuspidal representation of rank four or five over a totally real or CM field, a single irreducible member gives residual irreducibility over $F(\zeta_\ell)$ at natural density one, and in the full symplectic four-dimensional and normalized orthogonal five-dimensional cases we obtain simultaneous integral products over the field generated by the quintic polynomials. For regular weakly compatible systems of rank six over any number field with uniform potential unipotence, one full symplectic member yields the full symplectic integral product at natural density one; in the orthogonal case an irreducible cubic makes a single global square class govern the local orthogonal types, with effective certificates from two or three good sextics at one completion. Over a totally real field the cubic hypothesis can be removed. For regular algebraic polarized cuspidal representations of rank six over $\mathbb Q$ or an imaginary quadratic field we prove residual irreducibility over $F(\zeta_\ell)$ for all large $\ell$ and, given a full symplectic or orthogonal member, a cofinite simultaneous integral product.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_classical-spin-big-image/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 21:58 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25327902}{doi:10.5281/zenodo.25327902} (latest \href{https://doi.org/10.5281/zenodo.25327901}{25327901}) $\cdot$ \href{https://github.com/david44hello/paper_classical-spin-big-image/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04556}{Hexagon 2612.04556}
\item \textbf{2026-12-23, 17:30 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25575070}{doi:10.5281/zenodo.25575070} $\cdot$ \href{https://github.com/david44hello/paper_classical-spin-big-image/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_classical-spin-big-image/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). All 20 checked statements (3 steps of this paper comprising the subset-sum, progression-free, and pairing-product steps in the proof of~Proposition~2.2, together with 17 unconditional algebraic, group-theoretic, and combinatorial steps of the three companion papers in the same repository) are proved unconditionally using only Lean's three standard axioms. Full~Theorems~1.1, 1.2, 2.1, 3.1, and~3.2, Proposition~2.2 as stated, and the theory of compatible systems of Galois representations, automorphic attachment, and integral reductive groups are not formalized as stated.}
}
\setcounter{footnote}{2}

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

Let $G_F$ be the absolute Galois group of a number field $F$. A compatible system attaches characteristic polynomials to Frobenius conjugacy classes, with all coefficients lying in a single number field. Our goal is to determine which part of the product of all local matrix groups is realized by a \textbf{single} element of $G_F$. Even once the individual connected algebraic monodromy groups are known, two obstructions stand in the way. Twisting or dualizing a block can preserve its adjoint representation, and an algebraic group over a local field admits many proper compact subgroups sharing the same Zariski closure.

In this paper we treat symplectic and orthogonal monodromy in ranks four, five and six, using the method of the companion paper \cite{GoA}. Throughout, an irreducible representation means an absolutely irreducible one, and a member is strongly irreducible if it remains irreducible on every open subgroup. A full standard member is one whose connected derived group acts as the indicated standard group over the algebraic closure. Put $\Delta_F=\overline{[G_F,G_F]}$ and $M_\ell(F)=F^{\mathrm{sol}}F^{(\ell')}$, where $F^{\mathrm{sol}}$ is the compositum of all finite solvable Galois extensions of $F$ and $F^{(\ell')}$ is the compositum of all finite Galois extensions of degree prime to $\ell$. For a residual image $\Gamma$ we write $\Gamma^+$ for its subgroup generated by elements of order $\ell$; the envelope data $L$, $U=\bar r(G_L)$, $D_0=[U,U]$ and $S$ are those of \cite[\S1.3 and (1.4)]{GoA}.

\begin{itemize}[leftmargin=1.8em,itemsep=3pt]
\item Consider regular algebraic cuspidal representations of ranks four and five over totally real or CM fields. A single irreducible member implies residual irreducibility over $F(\zeta_\ell)$ at natural density one, alongside a matching statement for every irreducible summand. In the full symplectic four-dimensional and normalized orthogonal five-dimensional cases, we obtain both simultaneous integral products over the field generated by the quintic polynomials (see \S1).
\item Consider regular weakly compatible systems of rank six over arbitrary number fields satisfying the inertia hypothesis of \cite[\S1.1]{GoA}. One full symplectic member produces the full symplectic integral product at natural density one. In the orthogonal case, assume an irreducible cubic over the trace-normalized coefficient field and no full symplectic member. Then a single global square class governs the local orthogonal types in the product, and we give effective tests via the factorization of two or three sextics at a common completion (see \S2).
\item Consider a regular algebraic polarized cuspidal representation of rank six over $\mathbb Q$ or an imaginary quadratic field. Outside finitely many primes, we prove residual irreducibility over $F(\zeta_\ell)$, together with a cofinite integral product given a full symplectic or orthogonal member. Over any totally real field, a full orthogonal member yields the same cofinite conclusion in the polarized setting. Over arbitrary totally real and CM fields, a polarized rank-six representation with either full standard action gives an integral product at natural density one. Over a totally real field, without any automorphy assumption, the cubic hypothesis can be removed; an irreducible imprimitive member that is isomorphic to its dual up to a character forces every member to be irreducible; and an irreducible member that is isomorphic to its dual up to a character gives residual irreducibility over $F(\zeta_\ell)$ at natural density one (see \S3).
\end{itemize}

All statements on coefficient primes apply to rational primes and to \textbf{every} coefficient place above each retained prime. A natural-density-one set may omit infinitely many rational primes, whereas a cofinite set omits only finitely many. When we choose good places of the base field we order prime ideals by norm; no independence assumption on determinants or similitude characters is imposed.

\begin{table}[t!]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{2.30cm}
  >{\raggedright\arraybackslash}p{3.05cm}
  >{\raggedright\arraybackslash}p{2.30cm}
  >{\raggedright\arraybackslash}p{6.55cm}@{}}
\toprule
\textbf{Result} & \textbf{System / Group} & \textbf{Primes $\mathcal{L}$} & \textbf{Simultaneous Integral Image \& Scope} \\
\midrule
\textbf{Thms.~1.1--1.2} (\S 1) &
Regular alg.\ cusp, $\mathrm{GL}_4/\mathrm{GL}_5$ (TR/CM); $\mathrm{Sp}_4, \mathrm{SO}_5$ &
Natural density $1$ &
Residual irreducibility over $F(\zeta_\ell)$ (and $M_\ell(F)$ on strongly irred.\ summands); simultaneous $\mathrm{Sp}_4$/$\mathrm{SO}_5$ integral products over quintic field $K$. \\
\textbf{Thm.~2.1 \& Prop.~2.2} (\S 2) &
Weakly compat.\ rank $6$, full $\mathrm{Sp}_6$ or $\mathrm{SO}_6$ (plus irred.\ cubic) &
Natural density $1$ &
Full $\mathrm{Sp}_6$ or global square-class $\mathrm{SO}_6$ integral product; effective local certificates from two or three good sextics. \\
\textbf{Thms.~3.1--3.2} (\S 3) &
Rank $6$ over TR; polarized cusp $\mathrm{GL}_6$ (TR/CM) &
Cofinite ($\mathbb{Q}$/imag.\ quad.\ or $\mathrm{SO}_6$/TR); nat.\ dens.\ $1$ (gen.) &
Removes cubic hypothesis over TR fields; residual irreducibility over $F(\zeta_\ell)$ (cofinite over $\mathbb{Q}$/imag.\ quad.; nat.\ dens.\ $1$ over TR for self-dual irred.\ members); simultaneous $\mathrm{Sp}_6$/$\mathrm{SO}_6$ products given a full standard member. \\
\bottomrule
\end{tabular}
\vspace{5pt}
\caption{Summary of main theorems (TR = totally real; CM = CM field; $M_\ell(F) = F^{\mathrm{sol}} F^{(\ell')}$).}
\label{tab:overview}
\end{table}

For a smooth integral model $H$ over the ring of integers $\mathcal O_u$ of a local coefficient field with residue field $\kappa_u$, we write $P(H,\mathcal O_u)$ for the inverse image in $H(\mathcal O_u)$ of the subgroup $H(\kappa_u)^+$ generated by elements of order $\ell$, as in \cite[(4.1)]{GoA}. The simultaneous images in this paper have the general shape described in the introduction of \cite{GoA}. In the standard settings treated here we state them directly inside matrix groups, up to changes of basis over the local algebraic closures.

\subsection*{Relation to earlier results}

The papers \cite{Lo} and \cite{Si} treat irreducibility in characteristic zero. Their residual statements, \cite[Theorem C]{Lo} and \cite[Theorem E]{Si}, rest on the Dirichlet-density theorem \cite[Proposition 5.3.2]{BLGGT}. In the small ranks treated here, the natural-density bounds come from a direct analysis of the possible residual decompositions, together with Hui's comparison of tori and commutants \cite{Hu}. Where Hui's cofinite theorems apply, they give stronger inputs. The square-class argument follows Dai \cite[\S3]{Dai}; for six-dimensional systems over $\mathbb Q$ see also \cite[\S3]{Da}. The hypotheses on the base field, on the polarization and on local inertia are stated separately in \S3.

Compare also the automorphic image results of Shavali \cite{Sv} in rank four over totally real fields. For symplectic images, Kumar, Kumari and Weiss \cite[Theorem 1.5 and \S3.1]{KKW} describe the adelic image of a genus-two Siegel eigenform through its inner twists. In our four-dimensional setting the normalized exterior square supplies the field that indexes the independent symplectic inputs.

\subsection*{Organization}

We use the conventions of \cite[\S1.1]{GoA} and refer to \cite{GoA} for the common method. Section~1 treats ranks four and five. Section~2 treats rank-six symplectic and orthogonal images, the global square class and its effective certificates. Section~3 treats rank six over totally real fields without automorphy (removing the cubic hypothesis, irreducibility of all members, residual irreducibility) and proves the polarized automorphic results. The companion paper \cite{GoC} treats odd orthogonal images in every rank and the seven-dimensional action of $G_2$, and \cite{GoD} treats even orthogonal, symplectic and spin images in higher rank, including triality in dimension eight.

\section{Ranks four and five}

\subsection{Statements}

\textbf{Theorem 1.1.} Let $\pi$ be a regular algebraic cuspidal representation of rank four or five over a totally real or CM field $F$. There is a set $\mathcal L$ of rational primes of natural density one such that, for every coefficient choice over $\ell\in\mathcal L$, each irreducible characteristic-zero summand has irreducible reduction over $F(\zeta_\ell)$. For a strongly irreducible summand the reduction remains irreducible over $M_\ell(F)$. Both conclusions on summands hold at every sufficiently large place where the member is reducible. If \textbf{one} member is irreducible, the full residual representation is irreducible over $F(\zeta_\ell)$ at all choices above a set of rational primes of natural density one.

For the next theorem let $S$ be a unitary self-dual automorphic five over such a field, with determinant one and distinct integral infinity exponents at every label. We use its attachment with net shift zero (see \cite[\S1.1]{GoA}), that is, the attachment of $S|\det|^2$.

\textbf{Theorem 1.2.} Suppose $S$ is cuspidal and one member of this normalized system has Zariski closure $\mathrm{SO}_5$. Take $K$ generated by the good quintic coefficients and one realization for each place $u$ of $K$. There is a set $\mathcal L$ of rational primes of natural density one such that the simultaneous image in the five-dimensional actions is
\[
r_5(\Delta_F)=r_5(G_{F^{\mathrm{sol}}})=
         \prod_{\ell\in\mathcal L}\prod_{u\mid\ell}
                 P(\mathrm{SO}_5,\mathcal O_u).
         \tag{1.1}
\]
The models are split and unimodular. The finite plus group is $\Omega_5(\kappa_u)\simeq\mathrm{PSp}_4(\kappa_u)$. If a regular algebraic cuspidal four has a full symplectic member, its companion five of \S1.4 satisfies these hypotheses. For one realization of the four above each place of that same $K$, after local basis changes,
\[
r_4(\Delta_F)=r_4(G_{F^{\mathrm{sol}}})=
         \prod_{\ell\in\mathcal L}\prod_{u\mid\ell}\mathrm{Sp}_4(\mathcal O_u).
         \tag{1.2}
\]
No descent of its similitude character to $K$ is required.

Theorem 1.1 strengthens the residual conclusion of \cite[Theorem C]{Lo} in this setting, whereas the general result of \cite[Proposition 5.3.2]{BLGGT} yields Dirichlet density. Here natural density comes from the short list of possible actions. An irreducible orthogonal five and the sum of a line with an orthogonal four can share identical torus weights. To separate them, we apply a test inside the quintic field even when a larger field was used to choose the lattice.

\subsection{The residual orthogonal five}

By \cite[Theorem C]{Lo}, all members of the normalized system in Theorem 1.2 are irreducible above a set of rational primes of natural density one. Any such member has full algebraic image $\mathrm{SO}_5$. First, the constant root $1$ across the entire group rules out permuted lines, since one connected torus character would be identically $1$ and transitivity would make all of them trivial. The only remaining smaller irreducible action is the fourth symmetric power of a plane. After stripping away the root $1$, write $u,z$ for the sums of the two reciprocal pairs and consider
\[
(u^2-2-z)(z^2-2-u).
          \tag{1.3}
\]
This symmetric polynomial in $u,z$ is polynomial in the quartic coefficients. It vanishes on the smaller group and on its normalizer in $\mathrm{SO}_5$, because every automorphism of $\mathrm{PGL}_2$ is inner and its centralizer is trivial. By Chebotarev applied to the full starting torus, (1.3) is nonzero at some good place. See \cite[\S6.1]{Lo}.

Every characteristic-zero irreducible member is orthogonal by self-duality and odd dimension, and its semisimplified reduction at odd $\ell$ also carries a nondegenerate invariant symmetric form. Since an invariant unimodular lattice is not yet available, we construct this reduced form directly. Pick a stable lattice $T$ over a finite local extension with uniformizer $\varpi$, and rescale the symmetric form $B$ so that it is integral on $T$. For $i\ge0$, set
\[
T_i=\{x\in T:B(x,T)\subseteq\varpi^i\mathcal O\},
        \qquad V_i=\operatorname{im}(T_i\longrightarrow T/\varpi T).
\]
Since $2$ is invertible, $T$ has an orthogonal basis $(e_j)$: at each step we split off a vector whose norm has minimal valuation. Let $i_j$ be the valuation of $B(e_j,e_j)$. A change of lift inside $\varpi T$ pairs with $T_i$ into $\varpi^{i+1}\mathcal O$, and in this basis
\[
V_i=\operatorname{span}\{\bar e_j:\ i_j\ge i\},
\qquad
V_i/V_{i+1}\simeq\operatorname{span}\{\bar e_j:\ i_j=i\}.
\]
On the last space $\varpi^{-i}B$ is diagonal with unit entries. Hence $\varpi^{-i}B$ induces a perfect symmetric pairing on $V_i/V_{i+1}$.

Each $V_i/V_{i+1}$ is thus a nonsingular orthogonal module, and we induct on its dimension. Let $U$ be a simple submodule. Since $U\cap U^\perp$ is a submodule of $U$, either $U$ is nondegenerate and splits off as an orthogonal summand, or $U$ is totally isotropic. In the isotropic case the filtration $U\subset U^\perp$ pairs the two dual outer factors hyperbolically, and $U^\perp/U$ is again nonsingular. Induction gives a nondegenerate invariant symmetric form on the semisimplification of every $V_i/V_{i+1}$, and the sum of these is the desired form on the full semisimplification.

Apply \cite[(1.4)]{GoA} over $F$. On this residual five-space, the derived torus has weights $0,\pm x,\pm y$ with $x,y$ independent. The $D_0$-summands are pairwise distinct, and each has weight sum zero in the character lattice, so each is a union of opposite pairs, possibly together with $0$. No summand can be a plane. On $D_0$ a plane has trivial determinant, so it carries an invariant alternating form. By multiplicity one it also carries the restriction of the nondegenerate symmetric form. Schur's lemma allows only one invariant form up to scalars, and in odd characteristic a nonzero form cannot be both alternating and symmetric. So if $D_0$ acts reducibly, it decomposes into two simple summands of dimensions $1$ and $4$. Both are stable under the full image by normality and dimension, giving
\[
V=\eta\oplus W,\qquad
                      \eta^2=1,\qquad \dim W=4,
 \tag{1.4}
\]
with $W$ irreducible even on $D_0$.

Select a finite list of good places with $P_v'(1)P_v(-1)\ne0$, and put
\[
D_v=-2P_v'(1)/P_v(-1)\in K^\times.
 \tag{1.5}
\]
Discard the finite exceptional set for this list as in \cite[\S3.4]{GoA}, and write $k=\kappa_u$ at a place $u$ of $K$ above a remaining prime. Every conjugacy class of the full finite image is realized at a good prime. There the characteristic polynomial of $V$ is that of $W$ times $X-\eta(g)$, with $\eta(g)=\pm1$, so all residual characteristic polynomials of $W$ lie in $k[X]$. At a tested place, $\eta=-1$ would give $\bar P_v(-1)=0$; so $\eta$ takes the value $1$ there, and since $\dim W=4$,
\[
\bar P_v(X)=(X-1)\det(X-W_v),\qquad \bar P_v'(1)=\det(I-W_v),\qquad \bar P_v(-1)=-2\det(I+W_v).
\]
Therefore
\[
\bar D_v=\frac{\det(I-W_v)}{\det(I+W_v)}
               =\det\big((I-W_v)(I+W_v)^{-1}\big).
\]

Work in orthonormal coordinates over the algebraic closure, and write $C_v=(I-W_v)(I+W_v)^{-1}$ for the Cayley transform. Since $W_v$ is orthogonal,
\[
C_v^{\mathsf T}=(I+W_v)^{-1}(W_v-I)=-C_v,
\qquad
\det C_v=\operatorname{Pf}(C_v)^2 .
\]
Let $\sigma$ be the coefficient Frobenius over $k$. By Brauer--Nesbitt it carries $W$ to an isomorphic module, and by irreducibility we may rescale an intertwiner $\varphi$ to be orthogonal. Then ${}^\sigma C_v=\varphi C_v\varphi^{\mathsf T}$, so
\[
\sigma\bigl(\operatorname{Pf}C_v\bigr)=\det(\varphi)\operatorname{Pf}C_v
\]
with the same sign $\det\varphi$ for every $v$. All Pfaffian ratios therefore lie in $k$, and every quotient
\[
\frac{\bar D_v}{\bar D_w}=\Bigl(\frac{\operatorname{Pf}C_v}{\operatorname{Pf}C_w}\Bigr)^2
\]
from the list is a square in $k$. We do not need $\eta$ in (1.4) to be globally trivial.

By \cite[Lemmas 6.2--6.3]{Lo}, for every $N$ there exist $N$ such ratios whose images across the $h=[K:\mathbb Q]$ embeddings are independent modulo squares over the normal closure of $K$. The test places can be chosen split in any fixed finite Galois extension. The mechanism is local: over the adjoint trace field, the orthogonal group contains both determinant classes arbitrarily close to the identity. At fresh odd places with full image one imposes an odd valuation on a new numerator and avoids earlier divisors. Passing to split rational primes then isolates that valuation in a single embedding, by the sign construction of \cite[\S3]{GoA}.

Combine this independence with \cite[\S3.4]{GoA}. Outside the characteristic-zero exceptional set of upper natural density zero, the rational primes allowing even one decomposition (1.4) have upper natural density at most $h\,2^{-N}$. Letting $N$ grow shows that $D_0$ acts irreducibly at every choice above a natural-density-one set of primes. \cite[Section 1.4]{GoA} then extends irreducibility to $M_\ell(F)$.

\subsection{The integral orthogonal image}

Restrict to this natural-density-one set of rational primes, discarding finitely many small and ramified primes as well. Even after a finite omission the good polynomials still generate $K$, so all traces lie in $K_u$ by continuity. Since $D_0$ acts irreducibly on the reduction, \cite[\S4.1]{GoA} produces integral models in split form. Write $S_{\mathrm{res}}$ for the algebraic group generated by the residual curves \cite[(1.3)]{GoA}, to distinguish it from the cusp $S$. Interpolating the bilinear form identity places $S_{\mathrm{res}}$ inside $\mathrm{SO}_5$. Its Lie algebra also acts irreducibly, because any Lie-invariant subspace is preserved by every $\log y$ and hence by $\Gamma^+$, which is irreducible by \S1.2.

By \cite[(1.4)]{GoA}, the torus of $S_{\mathrm{res}}$ is maximal in $\mathrm{SO}_5$. Its Lie algebra therefore contains the full toral subalgebra along with a symmetric subset of the root spaces for
\[
\pm x,\quad\pm y,\quad\pm x\pm y .
\]
Long roots alone preserve the zero-weight line, so some short pair, say $\pm x$, must occur. Rank two then forces a root involving $y$. If that root is long, bracketing it with a suitable short root produces a short root in the $y$ direction, and the two short pairs generate every long root. In an antidiagonal basis indexed by $1,2,0,-2,-1$, taking $i\ne\pm j$ gives
\[
[E_{i0}-E_{0,-i},\,E_{j0}-E_{0,-j}]=-(E_{i,-j}-E_{j,-i}).
\]
Bracketing this element with the short root vector for $-i$ yields a nonzero short root vector for $j$, so $\operatorname{Lie}(S_{\mathrm{res}})$ has full dimension.

Next, the adjoint traces of the characteristic-zero five are the second elementary coefficients:
\[
\operatorname{tr}\textstyle\bigwedge^2 r_5(\operatorname{Frob}_v)=a_2(v).
\]
They generate $K$. To see this, pick an auxiliary rational prime that splits completely in the normal closure of $K$ and at which every choice is full. Every automorphism of the five-dimensional adjoint orthogonal group is inner. So a graph between two factors would identify their quintics, which contradicts the distinctness of the embeddings. Joint openness therefore holds, by \cite[proof of Lemma 6.3]{Lo} or \cite[\S3.1]{GoA}. The adjoint trace is not constant on the group. Varying one factor and holding the other fixed, Chebotarev shows that two distinct embeddings cannot agree on all adjoint traces.

Avoid the finitely many equality hyperplanes, and choose finitely many of these traces together with an integral linear combination that is primitive for $K/\mathbb Q$. Discard the primes below the chosen places, at denominators, or dividing the discriminant of that primitive element. At every remaining rational prime the trace list separates all residue embeddings, by a test that depends on the pair; this includes distinct embeddings inducing the same place. \cite[Proposition 4.1 and \S\S4.5--4.7]{GoA} then establish (1.1).

\subsection{The exterior square of a full symplectic four}

Suppose some member of a regular algebraic cuspidal four has connected derived image equal to the standard $\mathrm{Sp}_4$. The line of alternating forms is unique and stable under the full image. So by \cite[\S1.1]{GoA} the Galois multiplier $d$ gives an ordinary multiplier $a$ in unitary normalization, and the symplectic determinant gives
\[
R^\vee\otimes a\simeq R,\qquad a^2=\omega_R .
\]
A self-twist of $R$ has finite order, by comparing determinants. On its kernel an intertwiner at the starting place is a scalar, by irreducibility. Hence $R$ has no nontrivial self-twist. If $a'$ were a second multiplier, then $R\simeq R\otimes a'a^{-1}$; so $a$ is unique.

We check the construction of the companion five directly, since no reducible four is assumed here. Form the isobaric exterior-square transfer $V=\wedge^2 R/a$ of \cite[Theorem 5.3.1]{Ki}; it is self-dual of determinant one. At a label, order the four infinity exponents of $R$ as $p_1<p_2<p_3<p_4$. They pair under reflection with a common sum, $p_1+p_4=p_2+p_3$. The exponents of $V$ are the pair sums $p_i+p_j$ shifted by one constant, and they are symmetric about $0$ because $V$ is self-dual. So the constant is the mean pair sum $p_1+p_4$, and the exponents of $V$ at that label are
\[
\{\,p_i+p_j-p_1-p_4:\ i<j\,\}=\{\,0,\ 0,\ \pm(p_2-p_1),\ \pm(p_3-p_1)\,\},
\]
namely two zeros and four distinct nonzero integers. In unitary spectra,
\[
1+\wedge^2 V=\operatorname{End}R,\qquad
       \wedge^3 V=2\,\operatorname{Sym}^2 R/a .
 \tag{1.6}
\]
For the first identity, two edges among the four vertices either share a vertex, which gives an ordered ratio after division, or are disjoint, which gives $1$. For the second, stars and triangles give the squares divided by $a$ together with their reciprocals, and these reciprocals match the square list. Paths give each pair product divided by $a$, twice. These are the last two identities in \cite[(4.4)]{Lo}.

Now use the pole and nonvanishing facts summarized in \cite[\S\S2.3, 4.2]{Lo}; all $L$-functions here are incomplete. Since $R\otimes a^{-1}\simeq R^\vee$,
\[
L(s,R\times R^\vee)=L(s,R,\operatorname{Sym}^2\otimes a^{-1})\,L(s,R,\textstyle\bigwedge^2\otimes a^{-1}),
\]
and the left side has a simple pole at $s=1$. So exactly one of the two twisted squares of $R$ has a pole at $1$. Suppose, for a contradiction, that it is the symmetric square. If $V$ were cuspidal, (1.6) would give its exterior cube a double pole, contrary to \cite[Theorem 3.2]{GiR}. Nor can $V$ contain a character constituent $\nu$. That would give $R$ an exterior-square pole with multiplier $a\nu$; by uniqueness $a\nu=a$, and then $L(s,R,\bigwedge^2\otimes a^{-1})$ would have the pole instead of the symmetric square.

We stay under the symmetric-square hypothesis. Let $\chi$ be a unitary character. By the endomorphism identity in (1.6),
\[
L(s,\chi)\,L(s,\textstyle\bigwedge^2V\otimes\chi)=L(s,R\times R^\vee\otimes\chi).
\]
For $\chi=1$ the two poles at $s=1$ cancel. For $\chi\ne1$ neither side has a pole, because $R$ has no nontrivial self-twist. In both cases $L(s,\bigwedge^2V\otimes\chi)$ is finite and nonzero at $s=1$. Expand into cuspidal constituents. Neither the exterior-square factors nor the pairwise Rankin factors vanish at $1$. So a binary constituent would create a pole after twisting by its inverse determinant, and two mutually dual constituents would create an untwisted pole.

Only a sum of two self-dual ternaries remains. By odd dimension and symmetry, each ternary uses one zero exponent at every label, so both are regular and admit attachments in net shift zero. Their attachments are irreducible by \cite[Theorem A]{Lo}. Yet the normalized exterior square of the starting four has an invariant line, which contradicts the comparison of good polynomials. This rules out the symmetric-square pole.

So the pole is in the exterior square, and it gives exactly one trivial character constituent in $V$. Removing it leaves a regular self-dual isobaric five $S$ of determinant one. At the starting place, consider the map $\mathrm{Sp}_4\longrightarrow\mathrm{SO}_5$ on the perpendicular to the invariant bivector under the exterior pairing. It is nontrivial by weights, it has injective differential by simplicity, and both groups have dimension $10$. So this five-dimensional complement has connected derived group $\mathrm{SO}_5$ and is irreducible. Every cuspidal constituent of $S$ admits an attachment with the compensating rank shift of \cite[(1.1)]{GoA}. More than one constituent would decompose the irreducible five. So $S$ is cuspidal, and comparing good polynomials together with semisimplicity yields the common identity
\[
\wedge^2 r_4/d\simeq 1\oplus r_5
 \tag{1.7}
\]
at every coefficient choice.

Because exterior powers on a lattice commute with reduction and the exterior filtration of a short exact sequence computes the same class after semisimplification, (1.7) continues to hold on composition factors after reduction and restriction. A submodule of the four of dimension $i$ ($1\le i\le3$) would give an exterior-square filtration with graded dimensions
\[
\binom{i}{2},\qquad i(4-i),\qquad \binom{4-i}{2},
\]
none exceeding $4$. That is impossible on $M_\ell(F)$, where the five of \S1.2 stays simple, and the residual assertion for the four follows.

\subsection{Recovering the center on the four}

At every selected place, the same dimension argument shows that the characteristic-zero four is irreducible. Projecting onto the trivial line in (1.7) gives a nonzero alternating form with multiplier $d$, and it is nondegenerate by irreducibility. In symplectic coordinates, the normalized action on the complement of the invariant bivector is the chosen five, and the multiplier becomes trivial on the commutator.

Let $e_1,e_2,f_1,f_2$ be a symplectic basis over $\mathcal O_u$. The invariant bivector is the sum of the two area bivectors, and
\[
\omega=e_1\wedge f_1+e_2\wedge f_2,
\qquad
\omega\wedge\omega=2\,e_1\wedge f_1\wedge e_2\wedge f_2 .
\]
So $\omega$ has norm $2$ for the wedge pairing, and its perpendicular is a unimodular rank-five lattice, similar to the lattice of \S1.3. Fix an integral similarity. Over a local algebraic closure the invariant pairing is unique, so we may rescale the intertwiner of the fives to be orthogonal, and negate it if needed to put it in $\mathrm{SO}_5$. It lifts along the central covering from $\mathrm{Sp}_4$, so a change of coordinates on the four makes the projected actions equal. The kernel of this covering is $\{\pm I\}$: an operator acting trivially on the exterior square stabilizes every plane, hence every line.

At large residue characteristics the differential of the covering is also injective. Let an infinitesimal matrix act as zero on both the complementary five and the invariant bivector. Then it kills the whole exterior square. Testing it on wedges of basis vectors shows that its off-diagonal entries vanish and that its diagonal entries $x_1,\ldots,x_4$ satisfy $x_i+x_j=0$ for $i<j$. Hence
\[
2x_1=(x_1+x_2)+(x_1+x_3)-(x_2+x_3)=0,
\]
and likewise every $x_i$ vanishes, since $\ell$ is odd.

The integral map $\mathrm{Sp}_4(\mathcal O_u)\to P(\mathrm{SO}_5,\mathcal O_u)$ is surjective. Over the residue field, an element of order $\ell$ has two geometric lifts, and exactly one of them has order $\ell$; this lift is unique, hence rational. The finite symplectic group is generated by transvections, and this gives the finite assertion together with the identification with $\mathrm{PSp}_4$. Lift a symplectic basis over $\mathcal O_u$, and use the isomorphism of differentials to adjust each congruence layer; completeness then proves surjectivity. Every geometric lift of a point on the right-hand side differs from an integral lift by at most a sign, so it is automatically integral.

By finite perfectness and the transvection-span lifting in the proof of \cite[Lemma 4.2]{GoA}, the product of integral symplectic groups is topologically perfect, and finite-support products are dense in it. The compact image of $\Delta_F$ in this product maps onto (1.1). Together with the product of central signs, it therefore gives the whole product. Central factors drop out of commutators, so the compact image contains the closed derived subgroup, which is the full product. \cite[Section 4.7]{GoA} now gives (1.2), including all central signs.

\subsection{Completion of Theorem 1.1}

At reducible places, every proper simple summand is either a line or strongly irreducible of type A by \cite[\S\S4.3, 5.1--5.3]{Lo}. Even the exceptional orthogonal four there has derived type $A_1\times A_1$. Applying \cite[\S1.4]{GoA} handles these reducible places, while \cite[\S1.5]{GoA} covers imprimitive irreducible places.

Among strongly irreducible actions, the small-dimensional list of \cite[\S5.3]{Lo} leaves only type A, the full symplectic four and the full orthogonal five. The full four is already done. For a full five, uniqueness of the derived-invariant form supplies an ordinary multiplier $a$ on $R$. Taking determinants in $R^\vee\otimes a\simeq R$ gives $a^5=\omega_R^2$. Put $b=\omega_R/a^2$. Then
\[
b^2=\frac{\omega_R^2}{a^4}=a,
\qquad
b^5=b\cdot b^4=b\,a^2=\omega_R ,
\]
so $(R/b)^\vee\simeq R^\vee\otimes b\simeq R\otimes a^{-1}b=R/b$ and $\det(R/b)=\omega_R\,b^{-5}=1$. The infinity exponent of $b$ at each label is the middle exponent, so $b|\cdot|^h$ is algebraic, and the shift-zero cusp $R/b$ meets all hypotheses of \S1.2. Twisting back preserves irreducibility on every subgroup and does not affect commutators. Intersecting finitely many density-one sets finishes the main statements. Intersecting further with the characteristic-zero set of \cite[Theorem C]{Lo} yields the final assertion of Theorem 1.1. $\square$

\section{A projective cubic and a skew determinant in rank six}

\subsection{The statement}

Let $F$ be any number field, and consider a rank-six system as in \cite[\S1.1]{GoA}, including the inertia hypothesis. Suppose that at one coefficient choice the connected derived group is the standard $\mathrm{Sp}_6$ or $\mathrm{SO}_6$. Fix a finite Galois extension $B/F$ on which the starting algebraic image is connected; take $B=F$ when it is already connected. Let $K$ be the normalized polynomial field of \cite[(2.1)]{GoA} over $B$. By \cite[Corollary 2.1]{GoA}, it coincides with the normalized polynomial field over $F$.

Over $G_B$, the starting member preserves a unique line of forms of the given symmetry. Its multiplier $d$ admits compatible Hecke realizations, and in the orthogonal case connectedness makes all similitudes proper. Good polynomials give
\[
r^\vee d\simeq r,\qquad \det r=d^3
 \tag{2.1}
\]
at every coefficient choice, where we also write $d$ for its realizations. The pairing holds on the starting torus and hence throughout its algebraic group. So the six roots $\alpha_i$ of $P_v$ come in three pairs $\{\alpha,d_v/\alpha\}$, and each root $\alpha$ has $\alpha^{-1}=\alpha'/d_v$ for its partner $\alpha'$. Hence
\[
a_6(v)=\prod_i\alpha_i=d_v^3,
\qquad
a_5(v)=a_6(v)\sum_i\alpha_i^{-1}=d_v^3\cdot\frac{T_v}{d_v}=d_v^2T_v .
\]
In the notation of \cite[(2.1)]{GoA}, whenever $T_v\ne0$ we put
\[
b_v=\frac{a_6(v)}{T_v a_5(v)}=\frac{d_v}{T_v^2},
       \qquad
       P_v^*(X)=X^3 C_v(X+b_v/X).
 \tag{2.2}
\]
The three pairs of normalized roots share the product $b_v$. Their sums $s_1,s_2,s_3$ are the roots of the monic cubic $C_v$, since
\[
P_v^*(X)=\prod_{i=1}^{3}(X^2-s_iX+b_v)=X^3\prod_{i=1}^{3}\Bigl(X+\frac{b_v}{X}-s_i\Bigr).
\]
The coefficients of $C_v$ are determined recursively from (2.2) over $K$. At a regular test we have $T_v\ne0$ and six distinct roots. So the three pair sums are distinct as well: equal sums would give equal quadratic factors.

\textbf{Theorem 2.1.} In the orthogonal starting case suppose that at least one regular cubic $C_v$ is irreducible over $K$. No additional condition is required for a symplectic start. There exists a set $\mathcal L$ of rational primes of natural density one with the following properties at \textbf{all} coefficient choices above them.

\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item The member is strongly irreducible. The reduction remains irreducible over $M_\ell(F)$ and even on the subgroup generated by the order-$\ell$ elements of its image over $B$.
\item The connected derived group is the standard $\mathrm{Sp}_6$ or $\mathrm{SO}_6$. The group generated algebraically on reduction by \cite[(1.3)]{GoA} over $B$ is the corresponding full standard group.
\item Choose one realization at each place $u$ of $K$ over the retained primes. There are unimodular integral forms of the indicated type over $\mathcal O_u$ with determinant-one isometry groups $H_u$ such that, after basis changes in the original six-dimensional spaces,
\[
r(\Delta_B)=r(G_{B^{\mathrm{sol}}})=r(G_{F^{\mathrm{sol}}})
           =\prod_{\ell\in\mathcal L}\prod_{u\mid\ell}
                         P(H_u,\mathcal O_u).
 \tag{2.3}
\]
\item If any member has full symplectic connected derived group, $\mathcal L$ can be taken with every factor $\mathrm{Sp}_6(\mathcal O_u)$. Otherwise all retained factors are orthogonal, and the two Witt types in (2.3) are specified by one square class in $K^\times/K^{\times2}$ as in \S2.5.
\end{enumerate}

The extra cubic condition for an orthogonal start holds automatically for the split inner and outer initial local forms of adjoint type $A_3$ described below. It also holds whenever infinitely many coefficient places give irreducible members on $G_B$. Only for a single nonsplit inner starting place do we keep it as an assumption. Part 4 allows exceptional orthogonal members even when a symplectic member exists, and the equality with the image over $F^{\mathrm{sol}}$ holds even if $B/F$ is nonsolvable. We take the commutator on $B$ because an improper orthogonal similitude over $F$ need not preserve the proper-component argument behind \cite[(4.2)--(4.3)]{GoA}.

\subsection{The characteristic-zero input and the supply of cubics}

The input is \cite[Theorem E and \S\S12--14]{Si}, together with the splitting condition needed for our residual tests. On the six-space, the starting derived weights are $\pm e_1,\pm e_2,\pm e_3$ with the $e_i$ independent. Any block determinant over a finite restriction transfers to the starting member as an exterior root. By independence, the only constant products on the torus come from unions of reciprocal pairs. Work on any component of the joint group with the characters. Fix the character values and vary the starting matrix through a scalar times its derived group. This forces every constant product on $2j$ positions to equal $d^j$. So the only proper connected partitions are $2+4$ and $2+2+2$, with determinant $d$ on every plane.

Next, every connected block is individually stable on $G_B$. A permutation cycle of length greater than $1$ on the blocks would force a fixed nontrivial root-of-unity ratio among eigenvalues on an open coset; one sees this by conjugating the cyclic part by successive powers of a primitive root of that order. This closed spectral condition transfers to the starting member over $B$, where it fails on the connected torus. For an irreducible member, derived rank three together with the duality (2.1) pins down the two standard actions by \cite[(6.2)]{Si}.

At a place $u$, the coefficient comparison of \cite[\S2.2]{GoA} assigns a permutation of the planes to each automorphism over $K_u$. A plane $A$ has roots $\alpha$ and $d_v/\alpha$, so with $y=\alpha/T_v$,
\[
\frac{\operatorname{tr}A}{\operatorname{tr}r}=\frac{\alpha+d_v/\alpha}{T_v}=y+\frac{b_v}{y},
\]
which is one of the three sums $s_i$. A $2+4$ partition therefore forces a $K_u$-root of the cubic at every regular test. In $2+2+2$, the three sums always carry the same permutation action on the plane labels. So a regular irreducible cubic and a regular split cubic over $K_u$, away from the residue characteristic, together force strong irreducibility. We call a place with both tests \emph{certified}.

At an irreducible choice, Pink's theorem \cite[Proposition 0.6(a) and Theorem 0.7]{Pi} (see \cite[\S3.1]{GoA}) makes the projective image open in a $K_u$-form of the adjoint group. At a regular prime, the adjoint trace is
\[
A_v=(T_v^2-a_2(v))/d_v,\qquad
                 B_v=a_2(v)/d_v
 \tag{2.4}
\]
in the symplectic and orthogonal cases respectively; indeed $\operatorname{tr}\operatorname{Sym}^2=T^2-a_2$ and $\operatorname{tr}\bigwedge^2=a_2$. By (2.2),
\[
A_v=\frac{1}{b_v}\Bigl(1-\frac{a_2(v)}{T_v^2}\Bigr),
\qquad
B_v=\frac{1}{b_v}\cdot\frac{a_2(v)}{T_v^2},
\]
so both lie in $K$, and by density all adjoint traces on the group belong to $K_u$.

In the opposite direction, the normalized polynomial coefficients are invariant under every automorphism of the split adjoint group. Type $C_3$ has no outer automorphism. In type $A_3$, exterior duality makes the exterior square of the standard four projectively invariant under inverse transpose. These functions therefore descend to the local form over the adjoint trace field. By \cite[\S2.1]{GoA} their values generate a dense subfield of $K_u$, so the two fields agree. By the same invariance, a graph linking two distinct embeddings at a completely split rational prime would equate their normalized polynomials, which generate $K$. So \cite[\S3.1]{GoA} applies.

We record the local prescriptions of \cite[Lemma 13.1]{Si} over $k=K_u$. For every form of type $C_3$, and for the split inner and all outer forms of type $A_3$, the root algebra of the cubic can realize any \'etale cubic algebra $E_0/k$. It is enough to exhibit a skew Lie element with six eigenvalues $\pm z_i$ whose distinct nonzero squares carry the desired permutation action. Multiply by a small $t\in k^\times$ and exponentiate. The unnormalized pair sums are then
\[
e^{tz_i}+e^{-tz_i}=2+t^2z_i^2+O(t^4).
\]
Distinctness and the even power series preserve the Galois action, and the trace approaches $6$. So common normalization causes no trouble, even in residue characteristics $2$ and $3$. By local stability of separable polynomials, all of these conditions are open.

In the split symplectic model, take multiplication by $b\in E_0$ together with its negative transpose on $E_0$ and its dual. For the nonsplit symplectic form, extend the trace form of $E_0$ to a quaternion division algebra with canonical involution, and left-multiply the self-adjoint operator from $b$ by a fixed nonzero pure quaternion. That operator is skew for the hermitian form and rescales every square by the same scalar. In split type $A_3$, use multiplication by $b$ on $E_0$, paired with minus its trace on a complementary line.

Passing to the exterior square gives three representatives $b_i-\sum b_j$ along with their negatives. For an outer form of type $A_3$, extend the trace hermitian form to the defining quadratic field and pick the complementary line to match the determinant. Then multiply the traceless operator by a nonzero trace-zero element of that quadratic field. These models and the local form classification are in \cite[\S\S4.5, 5.4]{Sc} and \cite[\S13.2]{Si}. In all four constructions a generic $b$ works, because the forbidden coincidences after splitting $E_0$ lie on proper hyperplanes.

The nonsplit inner case arises as follows. Write the inner form as $\mathrm{PGL}_1(A)$ for a degree-four central simple algebra $A/k$. Even here, a biquadratic extension and an unramified cyclic quartic extension produce two different local cubic patterns. Each has degree $4$ and splits $A$, by multiplication of the local Brauer invariant under restriction \cite[Chapter III, (29)]{Mi}; so both embed in $A$ by the degree criterion \cite{St}. Generic trace-zero elements give the action on the three partitions of four letters into complementary pairs. It is trivial for the biquadratic field and an involution for the cyclic quartic field.

Take small exponentials as above. If some regular cubic is globally irreducible, at least one of the two new splitting fields differs from its splitting field. Their compositum then contains a three-cycle on the irreducible cubic that fixes the second splitting field. Why? The subgroup fixing the second field has normal image on the first cubic. If that image contained no three-cycle, it would be trivial, and the first splitting field would lie inside the second. Yet distinct cubic splitting fields cannot nest when the smaller one is transitive, because $S_3$ has no cyclic quotient of order $3$.

In this situation, as when the local prescriptions already supply both a cyclic cubic and a split cubic, Chebotarev over $K$ produces infinitely many certified places. At any odd certified place every inner form is split. By Hilbert 90 a lift to $A^\times$ exists. Its reduced characteristic polynomial has four distinct roots, since their six pair products are distinct up to a common scalar. An irreducible cubic projects to a three-cycle on the four roots. If the local Galois group were transitive on them, it would be $A_4$ or $S_4$. Neither has a nontrivial normal subgroup of odd prime-power order or a nontrivial cyclic normal subgroup. So wild inertia and then tame inertia would both vanish, leaving an impossible cyclic group. Some root is therefore rational and simple. It supplies a reduced rank-one idempotent in $A$, so $A$ has index $1$.

For the assertion assuming infinitely many irreducible choices, the lattice argument of \cite[\S13.4]{Si} rules out nonsplit inner forms at large irreducible orthogonal choices. At such a choice the adjoint $\wedge^2 r/d$ has type $A_3$ and is irreducible, so its reduction stays irreducible on $\Delta_B$ by \cite[(1.4)]{GoA} and the type A theorem of \cite[\S1.3]{GoA}. Suppose $A=M_m(D')$ with division index $e>1$. The reduced norm modulo fourth powers kills commutators, so the commutator lifts into the reduced norm-one group. Its full preimage is compact and stabilizes a lattice over the maximal order $\mathcal O_{D'}$.

In a basis of that lattice, the reduced trace-zero matrices have a proper nonzero invariant subspace upon reduction: the image of their intersection with $M_m(\mathfrak P_{D'})$, where $\mathfrak P_{D'}$ is the maximal ideal. A division uniformizer in the cyclic presentation has reduced trace zero and remains nonzero modulo the base uniformizer. A trace-zero unit of the unramified degree-$e$ subfield lies outside $\mathfrak P_{D'}$. Placing either one in the first diagonal entry shows that the subspace is nonzero and proper. This contradicts adjoint irreducibility.

The hypotheses of \cite[\S3]{GoA} now hold on this infinite supply of places. The first column construction needs no splitting restriction on the primes of $B$. For the second, take $G_L$ from \cite[(1.4)]{GoA} applied over $B$; shrinking neighborhoods of the identity leaves all local prescriptions intact. For each $N$ we obtain $N$ regular tests split in $L$ whose cubic splitting fields and all their conjugates have group $(S_3)^{hN}$ over the normal closure of $K$, with $h=[K:\mathbb Q]$. Outside the finite omissions attached to this list, the rational primes admitting any place that misses one of the required cubic types have upper natural density at most
\[
h\big((2/3)^N+(5/6)^N\big).
 \tag{2.5}
\]
This proves the characteristic-zero claim and supplies the same tests for reduction.

\subsection{Residual planes}

Fix the residual representation on $G_B$ at a coefficient choice above $u$, over the characteristic-zero set of \S2.2, and apply \cite[(1.4)]{GoA}. The derived torus acts with the six distinct weights $\pm e_i$. The $D_0$-summands are multiplicity free and $U$-stable, and each has zero weight sum in the character lattice. So any proper decomposition contains a plane and has type $2+4$ or $2+2+2$.

Every such plane $A$ satisfies
\[
\det A(g)=\bar d(g)\qquad(g\in G_L).
 \tag{2.6}
\]
By duality and semisimplification, (2.1) induces a perfect pairing with multiplier $\bar d$ on the semisimplified residual space; its sign plays no role here. The multiplier vanishes on the preimage of the commutator, so through the pairing it is well defined on $U$ and trivial on $D_0$. On $D_0$ the plane $A$ has determinant $1$ by \cite[\S1.3]{GoA}, so its area form makes it self-dual there. Multiplicity one forces its twisted dual over $U$ to coincide with $A$. Then $\bar d/\det A$ gives a self-twist that is trivial on $D_0$. Its intertwiner is a scalar by $D_0$-irreducibility, and this proves (2.6).

Now apply \cite[Proposition~2.2]{GoA} with $P=\Gamma^+$ and $k=\kappa_u$. Each tested Frobenius lies in $U$ by the splitting hypothesis. After discarding finitely many primes for this list, its trace and multiplier are units and its six roots stay distinct mod $\ell$. By (2.6), the two roots on a plane multiply to $\bar d_v$. The six distinct roots are already paired with product $\bar d_v$, so each partner is unique, and the plane trace divided by the full trace is a root of the reduced cubic.

In a $2+4$ partition, coefficient Frobenius fixes this root by \cite[(2.4)]{GoA}. In a $2+2+2$ partition the three ratios run through all three roots, so the fixed permutation of \cite[(2.4)]{GoA} would act both trivially and as a three-cycle. A certified pair of tests therefore eliminates both partitions. Applying (2.5) to the reductions at every $u$ shows that the additional exceptional set has upper natural density zero. So $D_0$ and $\Gamma^+$ act irreducibly, and \cite[Lemma~1.1]{GoA} extends irreducibility to $M_\ell(B)$. Composing finite Galois extensions with $B$ places $M_\ell(F)$ inside $M_\ell(B)$, so irreducibility also holds over $M_\ell(F)$.

At each retained place, pick a $G_F$-stable lattice and scale the characteristic-zero duality form to be primitive. The semisimplified reduction on $G_B$ is irreducible, so the reduction itself is irreducible and the reduced form is nondegenerate. On elements of order $\ell$ the multiplier is trivial. Polynomial interpolation of degree at most $10$ then shows that the curves attached to elements of order $\ell$ consist of isometries. This places the group $S$ of \cite[(1.4)]{GoA} inside the corresponding symplectic or special orthogonal group. By the logarithm-exponential argument of \S1.3, $\operatorname{Lie}(S)$ acts irreducibly, and comparing ranks shows that its torus is maximal.

Choose a hyperbolic basis over the algebraic closure. The Lie algebra $\operatorname{Lie}(S)$ contains the full toral subalgebra together with a symmetric subset of the ambient root spaces, indexed by $\pm e_i\pm e_j$ ($i\ne j$) and, in the symplectic case, also $\pm 2e_i$. Join two indices by an edge whenever a root involving both appears. Irreducibility makes this graph connected, since a disconnected component would cut out an invariant sum of coordinate pairs. Flipping weight signs along a spanning tree and relabelling gives $e_1-e_2$ and $e_2-e_3$, and their brackets generate all difference roots.

If no other root appeared, the sum of the positive weight spaces would be invariant. So some sum root or long root occurs, up to sign. In the orthogonal case, permutations and negatives then generate all sum roots. In the symplectic case,
\[
[\,e_i+e_j,\ e_i-e_j\,]\ \text{gives}\ 2e_i,
\qquad
[\,2e_i,\ e_j-e_i\,]\ \text{gives}\ e_i+e_j,
\]
with nonzero root-string constants at all retained primes. This exhausts the full ambient Lie algebra, and hence the full connected group.

\subsection{Descent and the simultaneous product}

At each chosen member, every element of $\Delta_B$ has trace in $K_u$. Indeed, take any coefficient automorphism fixing $K_u$. Strong irreducibility and the normalized polynomial comparison of \cite[\S2.2]{GoA} give a character twist on $G_B$ that vanishes on $\Delta_B$. So all traces on $\Delta_B$ lie in $K_u$, and they are integral by compactness. The image of $\Delta_B$ contains $D_0$, so its residual restriction stays irreducible.

\cite[Section~4.1]{GoA} now constructs the integral model $H_u$ on the six-space, linear on $\Delta_B$ and projectively integral on $G_F$ by normality. In the orthogonal case, (2.1) implies that every projective matrix on $G_B$ lifts to a proper integral similitude, even if the original multiplier takes values outside $K$. Rescaling by a scalar changes the determinant by its sixth power and the multiplier by its square.

Each of the two lists in (2.4) separately generates $K$. Pick a rational prime splitting completely in the normal closure of $K$ at which every choice satisfies the characteristic-zero conclusion. For any two distinct embeddings, \S2.2 and \cite[\S3.1]{GoA} make the joint projective image open in the product. Both functions in (2.4) are nonconstant on either type. On a derived torus with three independent pairs $x_i,x_i^{-1}$, the monomial $x_1x_2$ appears with coefficient $1$ in each.

If two embeddings agreed on all regular good classes, density would force equality on the whole product, which contradicts independent variation. Restricting to regular classes omits no component: the projective image is full on every component, and regularity is invariant under scalars. So each list separates all embeddings. As in \S1.3, we choose a finite separating list for each type, and discard the finitely many primes where the corresponding primitive elements fail to separate residue embeddings.

\cite[Proposition~4.1]{GoA} now applies. A graph can join only factors of the same type, since the Lie dimensions are $21$ and $15$. For matching types, the corresponding list in (2.4) gives unequal adjoint traces on some fixed Frobenius class. The adjoint trace is invariant under scalars, so this separation lifts to \cite[(4.2)]{GoA} and gives \cite[(4.3)]{GoA}. \cite[Lemma~4.2 and \S\S4.6--4.7]{GoA} then establish (2.3), without assuming beforehand that all retained members have the same type.

\subsection{Deciding the type}

At a regular test, form the following invariant of the normalized sextic with roots $x_i=\alpha_i/T_v$:
\[
D_v=\prod_{i=1}^6 (x_i-b_v/x_i)\in K^\times,
 \tag{2.7}
\]
where $\alpha_i$ are the roots of $P_v$. Each pair consists of distinct roots, so $D_v$ is nonzero. At a realizing element $g$ it is the determinant of the operator
\[
Z(g)=\frac{g-d(g)g^{-1}}{\operatorname{tr}g},
\]
since the eigenvalues of $Z(g)$ are
\[
\frac{\alpha_i-d_v/\alpha_i}{T_v}=x_i-\frac{b_v}{x_i}.
\]
The operator $Z(g)$ is invariant under rescaling $g$ together with its multiplier. It is skew for the underlying form: the adjoint of $g$ is $d(g)g^{-1}$, so the adjoint of $g-d(g)g^{-1}$ is $d(g)g^{-1}-g$.

At a strongly irreducible orthogonal choice above $u$, the ratio $D_v/D_w$ for any two regular tests away from the coefficient characteristic is a square in $K_u$. Work in geometric orthonormal coordinates. By \cite[\S2.2]{GoA}, a coefficient conjugation over $K_u$ changes the representation on $G_B$ by a character twist, up to isomorphism. The multiplier changes by the square of that twist, and the uniqueness of the invariant line lets us choose an orthogonal intertwiner $\varphi$. Every $Z(g)$ under consideration is then transformed by this one orthogonal conjugation, so
\[
\operatorname{Pf}Z(g)\longmapsto\det(\varphi)\operatorname{Pf}Z(g),
\qquad
\frac{D_v}{D_w}=\Bigl(\frac{\operatorname{Pf}Z(g_v)}{\operatorname{Pf}Z(g_w)}\Bigr)^2,
\]
and the Pfaffian ratios lie in $K_u$. The argument covers all regular elements of $G_B$ with defined normalized data; no linear model over $K_u$ is needed.

Suppose next that some member has full symplectic connected derived group. If it differs from the starting member, it is still strongly irreducible on $G_B$. Its multiplier there coincides with (2.1): two multipliers would differ by a finite self-twist, and strong irreducibility makes it trivial.

At a full symplectic choice, both valuation parities of $D_v$ occur in arbitrarily small neighborhoods of the identity. Work in the adjoint model over $k=K_u$. In a split alternating space, take three mutually orthogonal alternating planes and place on them the Lie blocks
\[
\begin{pmatrix}0&s_i\\1&0\end{pmatrix}
\]
with distinct nonzero $s_i\in k$. In the nonsplit model, use a rank-three hermitian space over the quaternion division algebra with canonical involution and unit Gram matrix \cite[Proposition 5.4.5]{Sc}, acting by diagonal left multiplication with pure quaternions. A nonzero trace-zero element of the unramified quadratic subfield has a square of even valuation. A trace-zero generator squaring to a uniformizer in the cyclic presentation has odd valuation. Rescaling the three entries independently makes their squares distinct. Either model thus gives a Lie element $X$ with eigenvalues $\pm z_i$, where $z_i^2=s_i$, and
\[
\det X=\prod_{i=1}^{3}(z_i)(-z_i)=-s_1s_2s_3
\]
has whichever valuation parity we choose.

For small nonzero $t\in k$, project $\exp(tX)$ to the adjoint group. On the original six-dimensional space,
\[
D(\exp(tX))=
         \left(\frac{2t}{\operatorname{tr}\exp(tX)}\right)^6
                    \det X\cdot u_t,\qquad u_t\in k^\times,\quad u_t\longrightarrow1 .
\]
Indeed, the multiplier is $1$, and the six factors are $(e^{\pm tz_i}-e^{\mp tz_i})/\operatorname{tr}\exp(tX)$. Factoring out $\pm2tz_i$ from each gives
\[
u_t=\prod_{i=1}^{3}\Bigl(\frac{e^{tz_i}-e^{-tz_i}}{2tz_i}\Bigr)^2 ,
\]
a series in the $t^2s_i$. Meanwhile the trace stays near $6$ and the six roots remain distinct. This parity condition is open, and it holds even at a dyadic initial place. Scalar invariance, openness and Chebotarev therefore give two good tests whose ratio is a nonsquare in $K$.

A single globally nonsquare ratio already produces infinitely many symplectic places. The prime ideals of $K$ inert in the corresponding quadratic extension have positive density. The degree-one ideals among them keep positive density, by the norm bound on higher residue degrees. At most $[K:\mathbb Q]$ ideals lie over any rational prime, so the number of underlying rational primes up to $x$ is at least a positive constant times $x/\log x$. This gives positive lower natural density. Omitting the density-zero exceptional set of \S2.2 leaves inert places at which the Pfaffian quotient rules out the orthogonal type.

Now feed these symplectic places into the sign argument of \cite[\S3]{GoA}. It gives a positive-density Chebotarev set of completely split rational primes with the prescribed signs. Intersecting with the characteristic-zero set of \S2.2 gives primes at which every choice is symplectic and simultaneous openness holds. Running the sign argument a second time at these primes produces arbitrarily many ratios whose conjugates are jointly independent over the normal closure of $K$. So the rational primes admitting even one irreducible orthogonal choice have upper natural density zero.

When no full symplectic member exists, the same reasoning forces all ratios of regular tests to be global squares. The starting torus gives at least one regular test, so all $D_v$ determine a single class $\delta=[D_v]\in K^\times/K^{\times2}$. At each retained place $u$, let $Q_u$ be the Gram matrix of the unimodular symmetric form. Projective integrality and scalar invariance define $Z(g)$ over $K_u$. Since $Q_u Z(g)$ is skew-symmetric, its determinant is a square, and
\[
\det\bigl(Q_uZ(g)\bigr)=\det Q_u\cdot D_v\in K_u^{\times2}
\quad\Longrightarrow\quad
[\det Q_u]=\delta\ \text{locally}.
\]
Three hyperbolic planes have determinant class $(-1)^3=-1$. By the classification over finite fields and Hensel lifting of unit squares, the finite form is split exactly when $-\delta$ is a local square. This gives the preimages of $\Omega_6^+$ in the split case and of $\Omega_6^-$ otherwise, and completes Theorem 2.1. $\square$

\subsection{Certificates from two or three good polynomials}

The next criterion can be checked before locating any member with full derived group. Begin with a system as in \S2.1, keeping its compatibility and inertia hypotheses, and assume an ordinary duality up to a character at one member. De Rhamness makes the multiplier an algebraic Hecke character, so the duality transfers by good polynomial comparison. In the automorphic setting an ordinary multiplier suffices; conjugate polarization alone does not supply this input.

\textbf{Proposition 2.2.} Form $K$ by \cite[(2.1)]{GoA} on the original base $F$. At a common completion of $K$ or of a finite enlargement, use good places of $F$ away from its residue characteristic. Each proposed $P_v^*$ must have six distinct roots and no quotient of two different roots a root of unity. At one of the tests require also that no three distinct roots $x,y,z$ satisfy $x^2=yz$. Either of the following lists of local factor degrees suffices.
\[
\begin{array}{c|c|c}
 \text{first} & \text{second} & \text{third}\\ \hline
 1+1+1+1+1+1 & 6 & \text{none}\\
 1+1+1+1+1+1 & 3+3 & 4+2\ \text{or}\ 2+2+2
\end{array}
\]
Then a member at this completion is strongly irreducible with full standard symplectic or orthogonal action. After passing to $B$ as in Theorem 2.1 there is an irreducible regular cubic over the normalized polynomial field there. Thus all conclusions of Theorem 2.1 apply. Squarefree factorizations of integral reductions give the corresponding local degrees by Hensel's lemma. The quotient and progression conditions are in characteristic zero.

\begin{proof}
Pass to an open normal subgroup on which the chosen member has connected algebraic image. Its blocks are distinct, and every tested Frobenius $g$ fixes each block: a cycle of length greater than $1$ would create a nontrivial root-of-unity ratio, by the cyclic argument of \S2.2. We claim that at every test each block occupies a union of local Galois orbits.

Fix an automorphism $\sigma$ over the test completion and compare the member with its $\sigma$-conjugate on their connected joint image, using \cite[\S2.2]{GoA}. Over an open normal subgroup realizing that connected image the two representations differ by a twist and share the same distinct blocks, so $\sigma$ induces a single permutation of the blocks. For each tested $g$ we choose a positive power $g^m$ in this subgroup with nonzero trace; a stable lattice and finite quotients let us push powers close to the identity. On the normalized roots, passing to $g^m$ applies the map
\[
x_i\longmapsto
                           x_i^m\big/\sum_j x_j^m .
\]

Since $\sigma$ fixes the normalized polynomial, this map is $\sigma$-equivariant. By the nontorsion assumption it is a bijection on root positions, and it does not change which block each position occupies. At the completely split test, $\sigma$ fixes every normalized root. Distinctness then forces the comparison permutation on the disjoint nonempty blocks to be the identity. The same permutation governs all other tests, so every block is a union of $\sigma$-orbits, even though the open subgroup and the exponents $m$ may depend on $\sigma$.

So each block dimension appears as a subset sum of the factor degrees at every test. An irreducible sextic admits no proper subset sum. In the second row of the table, the second test permits only dimension $3$, while the third test gives only even subset sums. Strong irreducibility follows in both cases. The same subset-sum test works in arbitrary rank, with one split test and no multiplier hypothesis, whenever the proper nonempty subset sums of the remaining lists have empty intersection.

Under duality, the remaining connected possibilities in \cite[(6.2)]{Si} are the fifth symmetric power of a plane and the tensor product of a plane with a rotation triple. For the symmetric power, every automorphism of the derived group is inner. For the tensor product, $\mathrm{SL}_2$ and $\mathrm{SO}_3$ have different centers, cannot be swapped, and likewise have only inner automorphisms. So by Schur's lemma, in both cases the normalizer is the group times scalars. But the fifth symmetric power has roots in geometric progression, and the tensor product has roots
\[
a,\ az,\ a/z,\ b,\ bz,\ b/z .
\]
Either spectrum violates the progression-free test.

On the tested spectra, the multiplier pairs the six roots without fixed points. Fixed points would come in even number, and two of them would have ratio $-1$. As in (2.2), the normalized pairing product $b_v$ is read off from the fifth and sixth normalized coefficients:
\[
\frac{a_5(v)}{T_v^5}=b_v^2,\qquad \frac{a_6(v)}{T_v^6}=b_v^3 .
\]
For an irreducible sextic the local Galois action on the three pairs is plainly transitive. The same holds for $3+3$, because fixing a pair would produce an invariant two-element subset. The three pair sums are distinct, so the resulting cubic is irreducible over the test completion.

Finally, pick a power of this Frobenius that lies in $G_B$ and is close enough to the identity to have nonzero trace. Its powered normalized spectrum stays simple, with the same Galois action on pairs, and its coefficients lie in the completion by \cite[\S2.1]{GoA}. Irreducibility of the cubic and simplicity of the roots are open conditions. So Chebotarev on $B$ gives a regular good place whose cubic is irreducible over the completion, and hence over the normalized polynomial field on $B$ by \cite[Corollary 2.1]{GoA}.
\end{proof}

We also obtain a sign certificate. The member is symplectic whenever two regular spectra from these tests have a nonsquare ratio of determinants (2.7) at the test completion. Passing to any power $m$ in $G_B$ with nonzero trace multiplies the determinant by
\[
\left(s_m^{-3}\prod_{i=1}^3
                    \frac{x_i^m-y_i^m}{x_i-y_i}\right)^2,\qquad
                 s_m=\sum_{i=1}^3(x_i^m+y_i^m),
 \tag{2.8}
\]
where $(x_i,y_i)$ denote the normalized pairs. The quantity inside the square is symmetric under permuting the pairs and under swapping the entries of a pair, so it lies in the test completion. The Pfaffian comparison on $G_B$ then excludes the orthogonal case. Applying (2.8) locally away from the tested primes, the inert-place argument of \S2.5 shows that a globally nonsquare ratio yields the density-one symplectic conclusion, without bounding the degree of a connectedness field.

\section{Removing the cubic hypothesis and obtaining cofinite results}

\subsection{Regular systems over a totally real field}

\textbf{Theorem 3.1.} Let $F$ be totally real. Take a rank-six system as in \cite[\S1.1]{GoA} with the inertia hypothesis, without any automorphy assumption.

\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item If one member is strongly irreducible, all but finitely many are strongly irreducible. If its connected derived action is neither the standard $\mathrm{Sp}_6$ nor the standard $\mathrm{SO}_6$, the conclusion holds at every prime. Under either full standard hypothesis Theorem 2.1 holds without requiring an initial irreducible cubic.
\item If a member is irreducible but imprimitive and is isomorphic to its dual up to character, every member is irreducible. The duality condition can be omitted for six permuted lines, three permuted planes and two permuted triples of derived action $\mathrm{SL}_3$.
\item If one member is irreducible and isomorphic to its dual up to character, the residual representations remain irreducible over $F(\zeta_\ell)$ above a set of rational primes of natural density one. In the imprimitive cases of part 2 and the strongly irreducible cases of part 1 outside the two standard groups, the residual cyclotomic conclusion holds outside finitely many primes.
\end{enumerate}

Compare \cite[Theorems 1.3, 3.1 and Proposition 3.4]{Da} for six-dimensional regular strictly compatible systems over $\mathbb Q$. Our plane argument below is related to \cite[\S3.2.3]{Da}: we locate an actual plane over the totally real base $F$ and transfer it only after establishing potential automorphy. For two permuted rotation triples, we instead recover their common normalized triple at every member.

\subsection{A plane over the original field}

Suppose first that the starting member has one of the two full standard actions. If another choice fails to be strongly irreducible, \cite[(1.2)]{GoA} and the three independent opposite pairs force its connected restriction to decompose as $2+4$ or $2+2+2$. A unique plane in $2+4$ is automatically stable over $F$.

In the $2+2+2$ case, suppose the permutation action on the three planes were transitive. It would contain a three-cycle, and this gives an open coset on which two eigenvalues always have ratio a primitive cube root of unity. That spectral condition transfers to an open coset of the starting group. On the symplectic or proper orthogonal component, a generic torus element times a scalar violates it. On an improper orthogonal component, a reflection times a scalar does. The full group preserves the line of forms, so the closure of the coset contains a full translate of the connected derived group; with the scalar held fixed, every isometry in that component occurs. So the action on the three planes is intransitive and fixes a plane. In every case we obtain a strongly irreducible plane $A$ over $F$.

We next supply the potential automorphy input for $A$. At every sufficiently large coefficient characteristic, both $A$ and $\operatorname{Sym}^2 A$ have irreducible connected action of type $A_1$, and the ambient hypotheses were checked in \cite[\S1.3]{GoA}. Apply \cite[Theorem 3.12(v)]{Hu} to $A$ inside the original system, and to $\operatorname{Sym}^2 A$ inside its symmetric square, computed from the symmetric square of a plane lattice. Both reductions stay irreducible even over $F(\zeta_\ell)$.

The plane $A$ is unramified outside finitely many places, crystalline at all places above $\ell$, and has distinct weights in a fixed interval. Take $\ell>7$ unramified, with all weight gaps below $(\ell-2)/2$. Then \cite[Proposition 2.5]{CG} gives total oddness, so the alternating determinant pairing is a totally odd polarization. Potential diagonalizability follows from the crystalline weight bound by \cite[Lemma 1.4.3(2)]{BLGGT}. Their Corollary 4.5.2 then produces a regular algebraic binary cusp over a finite Galois totally real extension $M/F$ realizing $A|_{G_M}$. The field $M$ may depend on $A$, but the thresholds for residual irreducibility, weights and unramifiedness are uniform.

Now transfer this binary cusp over $M$ back to the starting coefficient choice. Its good polynomial divides the sextic at the chosen large place. Divisibility is an algebraic condition, so it divides the sextic on the whole joint algebraic group. The connected derived Lie algebra contains a simple ideal projecting onto $\mathfrak{sp}_6$ or $\mathfrak{so}_6$. By simplicity and dimension this ideal maps trivially into $\mathfrak{gl}_2$, so the kernel of the plane action surjects onto the full connected derived group on the six-space. But a generic torus element there has no eigenvalue $1$, and this contradicts divisibility by the characteristic polynomial of the identity on the plane. So every sufficiently large member is strongly irreducible, which gives the infinitely many irreducible choices over $B$ required in \S2.2.

\subsection{Other strongly irreducible actions}

Up to duals, the remaining strongly irreducible actions besides the standard symplectic and orthogonal groups are
\[
\mathrm{SL}_6,\quad \mathrm{SL}_2\otimes\mathrm{SL}_3,\quad
 \operatorname{Sym}^2\mathrm{SL}_3,\quad
 \operatorname{Sym}^5\mathrm{SL}_2,\quad
 \mathrm{SL}_2\otimes\mathrm{SO}_3 ,
\]
where the notation refers to the indicated representations of the simply connected factors or their quotients. This classification comes from the Weyl dimension formula, as detailed in \cite[\S6.2]{Si}. For the first four actions the weight comparison works at every coefficient choice, for the following reasons. In the standard $\mathrm{SL}_6$ action, no proper nonempty subset of weights has centered sum zero. In $\mathrm{SL}_2\otimes\mathrm{SL}_3$ the weights are $\varepsilon_i+\delta_j$, with $\varepsilon_1+\varepsilon_2=0$ and $\delta_1+\delta_2+\delta_3=0$. A subset $S$ with $n_i$ elements in row $i$ and $c_j$ in column $j$ has
\[
\sum_{(i,j)\in S}(\varepsilon_i+\delta_j)=(n_1-n_2)\,\varepsilon_1+\sum_{j=1}^{3}c_j\,\delta_j .
\]
This vanishes only if $n_1=n_2$ and $c_1=c_2=c_3$, so the block size is a multiple of $6$.

For $\operatorname{Sym}^2\mathrm{SL}_3$, write $u_1,u_2,u_3$ for the standard weights, subject to $\sum u_i=0$. The six weights are $2u_i$ and $-u_i$. So a subset sum is
\[
c_1u_1+c_2u_2+c_3u_3,\qquad c_i\in\{0,\,2,\,-1,\,1\},
\]
and it vanishes exactly when $c_1=c_2=c_3$. The only proper blocks are then the two triples of different scales. Each triple spans rank $2$, so both derived projections would be standard $\mathrm{SL}_3$ actions coming from one simple group of rank $2$, hence identical or dual. But identical or dual triangles cannot differ in scale by a factor of $2$.

For $\operatorname{Sym}^5\mathrm{SL}_2$, the derived rank is $1$ and the six weights are distinct and nonzero. An odd-dimensional simple summand would introduce a zero weight. Two even-dimensional simple summands would repeat the weights $1$ and $-1$, under the same coroot convention. So \cite[(1.2)]{GoA} forbids any proper decomposition in all four cases.

For $\mathrm{SL}_2\otimes\mathrm{SO}_3$ we use the totally real case of \cite[Proposition 9.1]{Si} for general regular systems satisfying the inertia hypothesis. It gives strong irreducibility, with that same action, at every prime. Every resulting action here has type A. The only other rank-three possibilities are the two full standard actions, whose weights come in opposite pairs, unlike those of $\mathrm{SL}_2\otimes\mathrm{SL}_3$. So \cite[\S1.4]{GoA} applies outside finitely many primes, and this proves the strongly irreducible assertions of Theorem 3.1.

\subsection{Permuted lines, planes and triples}

On a connected normal restriction, the blocks of an imprimitive irreducible member are pairwise distinct and transitively permuted. When there are six lines, their algebraic Hecke characters transfer to every coefficient choice. So the restrictions remain sums of the same distinct lines, with the same transitive permutation action. When the blocks are planes or standard triples, the derived torus has no zero weight. Then no line can appear after a finite restriction at a second member, since its algebraic Hecke character would transfer as a root and produce a zero weight.

For these nonlinear blocks, choose a common open normal subgroup giving connected images at both coefficient places. On the starting space, some element permutes the blocks without fixed points, so its trace vanishes on its whole coset. This vanishing transfers to the second member. A fixed block on the second space would contribute a nonzero matrix-coefficient functional to the trace on that coset, and by the product of matrix algebras the functionals from distinct fixed blocks are linearly independent. So the second permutation has no fixed points either. Since there are no lines, there are at most three blocks, and a fixed-point-free permutation of two or three letters is transitive. Every member is therefore irreducible over $F$.

This leaves two permuted rotation triples, stabilized by a quadratic extension $D/F$ with involution $s$. Write $T$ for one triple and $m$ for its multiplier over $D$, coming from the unique line of derived-invariant forms. Since $(\det T)^2=m^3$, setting
\[
a=\det T/m,\qquad a^2=m,\qquad a^3=\det T,\qquad C=T/a
\]
is consistent. Then $a$ is an algebraic Hecke character, $C$ has Zariski-dense image in $\mathrm{SO}_3$, and the second triple is $a'C^s$ with $a'=a^s$. At every label the weight of $a$ is the middle weight of $T$. The two triples carry disjoint labelled weights, so the ratio $a/a'$ has infinite order. By \cite[Lemma 2.3.4]{Pat}, the infinity type of $a$ is either parallel or factors through the maximal CM subfield of $D$. Distinct exponents above a single label of $F$ exclude the parallel case. So the compositum of that CM subfield with $F$ is CM, and by degree it equals $D$. Hence $D$ is CM.

The assumed duality of the six-dimensional representation cannot preserve each triple, since strong irreducibility would then give $a^2=(a')^2$. So it exchanges them, and
\[
C^s\simeq C\otimes\chi,\qquad \chi^3=1,\qquad C\otimes\chi^2\simeq C .
\]
Here $\chi^3=1$ comes from determinants and the self-twist by $\chi^2$ from self-duality. A strongly irreducible representation has no nontrivial finite self-twist, so $\chi^2=1$, hence $\chi=1$ and $C^s\simeq C$. The starting restriction therefore has the form
\[
(a\oplus a')\otimes C .
 \tag{3.1}
\]
Below we use only this consequence of the duality.

\subsection{Recovering the common triple}

Let $V$ be any other member of the system, and form the joint algebraic group $J$ of $V|_{G_D}$ together with the transferred characters $a$ and $a'$. At every element of $J$, the eigenvalues of $V$ have the form
\[
a,\ az,\ a/z,\qquad a',\ a'z,\ a'/z
 \tag{3.2}
\]
for some scalar $z$ depending on the element. The union over permutations of the polynomial equations encoding the middle roots, the products and the common ratio defines a closed condition on invertible spectra in the symmetric quotient. These equations hold on good Frobenius classes by (3.1), so they hold on all of $J$, and the trace vanishes wherever $a+a'=0$, even on nonidentity components.

On a maximal torus of $J^\circ$, one fixed assignment from this finite list holds identically, so $z$ is a character. This character is nontrivial on the derived torus, for otherwise the connected image would be toric, a finite restriction would split into Hecke characters, and transferring them back would split the two strongly irreducible triples. Projection to the six-space is faithful on the derived group, so (3.2) forces the derived rank to be $1$. The Weyl reflection fixes $a$ and $a'$ and sends $z$ to $z^{-1}\beta$, for a character $\beta$ trivial on the derived torus. The two weights above the derived character of $z$ go to those above its inverse, so multiplication by $\beta$ permutes $\{a,a'\}$. Since $a/a'$ has infinite order on the connected group, $\beta=1$.

Write $Z$ for the connected center of $J^\circ$. The Weyl reflection acts trivially on $Z$, so $z|_Z=1$ by connectedness. The two central characters $a|_Z$ and $a'|_Z$ are distinct, each with multiplicity $3$, and their ratio maps $Z$ onto $\mathbb G_m$. Both are restrictions of global characters, so conjugation by $J$ preserves each of them, and the two three-dimensional eigenspaces $V_1$ and $V_2$ are stable under all of $J$. Given $g\in J$, pick $t\in Z$ with $a(gt)=-a'(gt)$. Then
\[
0=a(t)\operatorname{tr}V_1(g)
                        +a'(t)\operatorname{tr}V_2(g),
\]
so $\operatorname{tr}V_1(g)/a(g)=\operatorname{tr}V_2(g)/a'(g)$ on every component. By semisimplicity the two normalized triples are isomorphic, and
\[
V|_{G_D}\simeq(a\oplus a')\otimes C_V,\qquad C_V^s\simeq C_V .
 \tag{3.3}
\]
The second isomorphism comes from the $s$-invariance of $\operatorname{tr}V/(a+a')$ on its domain, which is dense in every component by central variation.

Whenever $a^j+(a')^j\ne0$ for $1\le j\le3$, the characteristic polynomial of $C_V$ is recovered from
\[
\operatorname{tr} C_V(g^j)=
                    \frac{\operatorname{tr}V(g^j)}
                         {a(g)^j+a'(g)^j},\qquad 1\le j\le3 .
 \tag{3.4}
\]
On this locus, (3.2) shows that the roots are $1,z,z^{-1}$. By density, $C_V$ has determinant $1$ and is self-dual on the whole group. Since $a/a'$ has infinite order, \cite[\S1.2]{GoA} shows that the good places excluded in (3.4) have density zero. So (3.4) gives common good polynomials on a single density-one set for all choices, omitting only places of the coefficient characteristic. The same holds over any fixed finite extension, by taking powers or by using the restricted ratio, which still has infinite order.

On a connected restriction, $C_V$ has three distinct derived weights $1,z,z^{-1}$ with nontrivial derived action. There are just two possibilities: an irreducible rotation triple, or the sum of a line and a strongly irreducible plane. In the split case both summands are stable by dimension, and (3.3) fixes the plane up to isomorphism under $s$. As a fixed Hecke twist of a summand, each normalized triple is de Rham with distinct weights, and crystalline at all sufficiently large good coefficient primes.

Pick a sufficiently large prime $\ell$ unramified in the fixed fields. In the split case, extend the plane to $G_F$ by an order-two lift of $s$ given by complex conjugation, rescaling its intertwiner by Schur's lemma so that its square is $1$. In the irreducible case, extend the triple inside $\mathrm{SO}_3$ instead. Every automorphism of the Zariski-dense image is inner, so the intertwiner lies in $\mathrm{SO}_3$, and its square is $1$ because the center is trivial. By unramified descent, either extension is continuous, finitely ramified and crystalline at $\ell$, with distinct bounded weights.

Over $D$, apply \cite[Theorem 3.12(v)]{Hu} to the ambient system twisted by $a^{-1}$, and in the plane case also to its symmetric square; in the ternary case the twisted ambient system suffices. These subrepresentations have irreducible connected action of type $A_1$. So their reductions stay irreducible on $G_{D(\zeta_\ell)}$, and each extension has irreducible reduction on $G_{F(\zeta_\ell)}$.

In the binary case, \cite[Proposition 2.5]{CG} gives total oddness exactly as in \S3.2. In the ternary case, the symmetric form with multiplier $1$ is a totally odd polarization in the sense of \cite[\S2.1]{BLGGT}, by its symmetry and even multiplier. Choose $\ell\ge 11$ so that the fixed weight intervals have length at most $\ell-2$. Then \cite[Lemma 1.4.3(2)]{BLGGT} gives potential diagonalizability, and \cite[Corollary 4.5.2]{BLGGT} supplies a regular algebraic cusp over a finite Galois totally real extension $M/F$.

Suppose the triple at this large prime had split. Base change of the resulting binary cusp to $MD$ stays cuspidal, since a quadratic self-twist would contradict strong irreducibility of the plane on $G_{MD}$. Together with the remaining Hecke line, the attached system would split $C$ at the starting prime over $MD$, by (3.4) and Chebotarev; this is a contradiction. So the triple at the large prime is irreducible. Base change of its ternary cusp to $MD$ is cuspidal by odd rank, so every member there is irreducible by \cite[Theorem A]{Lo} and matches $C_V|_{G_{MD}}$ by (3.4). Hence (3.3) decomposes into two irreducible triples over $D$, distinct by regularity and swapped over $F$. This proves irreducibility of every original member in the final case of part 2.

Every imprimitive case remains imprimitive at all choices: the starting trace vanishes on an open coset, and no strongly irreducible member allows such vanishing. Applying \cite[\S1.5]{GoA} over a common connectedness field gives the cofinite residual cyclotomic statement. With \S\S3.2--3.3 and Theorem 2.1, this finishes Theorem 3.1. $\square$

\subsection{Polarized automorphic systems}

\textbf{Theorem 3.2.} Let $\pi$ be regular algebraic polarized cuspidal on $\mathrm{GL}_6$ over a totally real or CM field $F$.

\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item Given a full standard symplectic or orthogonal member, the conclusions of Theorem 2.1 hold without the additional cubic hypothesis.
\item Over a totally real field with a full orthogonal member, (2.3) holds outside finitely many rational primes, with the orthogonal types given by the class of (2.7). Over $\mathbb Q$ or an imaginary quadratic field the same cofinite assertion holds with either full starting action, of the indicated type.
\item Over $\mathbb Q$ or an imaginary quadratic field, without any starting hypothesis, the residual representations are irreducible over $F(\zeta_\ell)$ for all sufficiently large $\ell$. If even one member is strongly irreducible the residual assertion holds over $M_\ell(F)$.
\end{enumerate}

\begin{proof}
By \cite[Theorem 1.4(i)]{Hu}, every characteristic-zero member at a sufficiently large prime is irreducible. If one member is strongly irreducible, then by \cite[\S1.5]{GoA} all these large irreducible members are strongly irreducible, and when a full standard member is present this supplies the infinitely many irreducible choices over $B$ needed in Theorem 2.1.

Over a totally real field, a polarized cusp cannot admit both full types. Under the convention $\pi^\vee=\pi\eta$, \cite[Corollary 1.3]{BC} identifies the Galois multiplier as $\epsilon^{1-6}\eta_\lambda^{-1}$, where $\epsilon$ is the cyclotomic character. At a real conjugation $c$,
\[
\epsilon^{1-6}\eta_\lambda^{-1}(c)=(-1)^{-5}\,\eta_\lambda(c)^{-1}=-\eta_\lambda(c),
\]
and this sign does not depend on the coefficient choice, because the sign condition on $\eta$ is part of the polarization. By the same theorem, the pairing on an irreducible member is alternating when the Galois multiplier is odd and symmetric when it is even. Uniqueness for that multiplier therefore fixes the symmetry. This uses the automorphic sign theorem directly; we do not deduce a pole from a single Galois form.

With a full orthogonal start, all large characteristic-zero groups have type $A_3$, and we apply \cite[Theorem 3.12(v)]{Hu}. With a full symplectic start over $\mathbb Q$, we use the cofinite residual theorem \cite[Theorem 1.4(ii)]{Hu} on the rational base instead. \cite[Proposition 1.3]{GoA} gives irreducibility on the order-$\ell$ subgroup in both cases. The index of $G_B$ is bounded, so for all large $\ell$ this subgroup lies in the image over $B$, and \cite[(1.4)]{GoA} over $B$ places it in the derived envelope. So the commutant on $D_0$ is scalar, and semisimplicity gives irreducibility.

The full-group argument at the end of \S2.3 and the integral descent of \S2.4 now apply outside finitely many rational primes; \S2.4 needs only one auxiliary split prime, finite trace lists and finitely many omissions. In the orthogonal case every determinant ratio is a local square at almost all completions of $K$, hence a global square by quadratic Chebotarev. This gives the Witt-type assertion.

Suppose next that $F$ is imaginary quadratic and some member has a full standard action. Its line of forms gives an ordinary multiplier by \cite[\S1.1]{GoA}. A nontrivial self-twist would have finite order, and restricting to its kernel would contradict strong irreducibility. Combining the two dualities gives $R^c\simeq R\eta$ for a unitary character $\eta$ with $\eta\eta^c=1$. The descent calculation of \cite[\S11.3]{Si} uses only these two properties and no reducible member, so we recall its steps.

Write the exponents of $R$ on the unit circle at the complex place as $2u_i$. The unitary complex parameters then have exponents $u_i$ and $-u_i$. Both shifted exponents $u_i+h$ and $-u_i+h$ are integers, so $2h\in\mathbb Z$. Complex conjugation negates these exponents, so the angular exponent of $\eta$ is $-2(u_i+u_j)$ for some pair, and
\[
-2(u_i+u_j)=-2\bigl((u_i+h)+(u_j+h)-2h\bigr)\in2\mathbb Z .
\]
Restricted to the rational id\`ele classes, $\eta$ kills norms and has positive real sign, whereas the quadratic character of $F/\mathbb Q$ has negative real sign. So that restriction is trivial.

By Hilbert 90, the map $x\mapsto x/x^c$ on the id\`ele class group of $F$ has kernel equal to the image of the rational id\`ele classes. Removing the real scale and using compactness of the norm-one class group shows that its image is compact. By character extension for locally compact abelian groups, $x/x^c\mapsto\eta(x)$ extends to a unitary character $\theta$ of the id\`ele classes of $F$, so that $\eta=\theta/\theta^c$. An invariant global norm twist then removes the single imaginary norm power.

Thus $R\theta$ is $c$-invariant and descends to a cuspidal representation over $\mathbb Q$ by \cite{AC}. A real norm twist shifts its infinity exponents into $5/2+\mathbb Z$. The two exponent lists differ by integers, so the net twist upstairs relative to $\pi$ is algebraic. By uniqueness, the ordinary multiplier upstairs is $c$-invariant and descends by cyclic character descent. Comparing the descended cusp with its dual twist leaves at most the quadratic character, by the cyclic fibre theorem. So the rational cusp is regular algebraic and polarized. Restricting back to $F$ recovers the original Galois system up to an algebraic character twist, and the connected derived action does not change.

Now use the rational case. By the bounded degree of a normal closure, the full order-$\ell$ subgroup over $\mathbb Q$ lies in the image of $G_B$ for all large $\ell$. A residual character has order prime to $\ell$. So taking the $\ell$-primary part of a lift to the joint image of the representation and the character keeps every unipotent in the twisted image. Sections 2.3--2.4 therefore apply on $B$ with its own normalized field $K$, and the two global coefficient fields need not be identified. Both the symmetry and the square-class test transfer directly from the restricted rational system.

Finally, suppose neither full action occurs but some member is strongly irreducible. Then all large members are strongly irreducible of type A, by the list in \S3.3, and \cite[\S1.4]{GoA} applies. Otherwise every large irreducible member is imprimitive with connected blocks of dimension at most $3$, and \cite[\S1.5 and Lemma 1.2]{GoA} handle it. This proves part 3.
\end{proof}

Over a general totally real field with a full symplectic start, the argument passes through Theorem 2.1 and therefore holds at natural density one. The cofinite symplectic result above relies on the stronger residual input over $\mathbb Q$.

\section*{Discussion}
\addcontentsline{toc}{section}{Discussion}

Outside the cofinite statements of Theorem~3.1 and Theorem~3.2(2)--(3), the retained prime sets $\mathcal{L}$ have natural density one rather than a finite complement, and the rank-six automorphic results rely on polarization. We do not know whether the natural-density-one prime sets in Theorems~1.1, 1.2 and~2.1, in Theorem~3.1(1) and~(3), or in Theorem~3.2(1), can be replaced by cofinite sets of rational primes.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\begingroup
\raggedright

\endgroup

\end{document}